\documentclass[11pt]{article}
\usepackage{amsmath,booktabs,hyperref}
\title{Upper bounds for sum-distinct sets, $n=21$--$31$ (OEIS A276661)}
\author{Crypto Relic}
\date{28 December 2026}
\begin{document}\maketitle
\begin{abstract}
Explicit sum-distinct sets $S_n$, $n=21$--$31$, with maxima below the
Conway--Guy bound A005318$(n)$ by $4.03$--$5.69\%$, improving bounds in
OEIS A276661 (rev.\ \#108). Iterated lift from Sharp's $n=20$ witness
(max $256715$). Each set verified exactly: $2^n$ distinct subset sums.
Optimality not claimed.
\end{abstract}
\section{Construction}
$T=\{c\}\cup\{c+s:s\in S\}$, $c\in S$ chosen keeping $T$ sum-distinct.
\section{Results}
\begin{center}\begin{tabular}{rrrr}\toprule
$n$&$a(n)\le$&A005318$(n)$&improvement\\\midrule
21&508979&530356&4.03\%\\22&1009243&1051905&4.06\%\\
23&2001390&2095003&4.47\%\\24&3969216&4172701&4.88\%\\
25&7872514&8311101&5.28\%\\26&15679110&16554194&5.29\%\\
27&31228703&32973536&5.29\%\\28&62200691&65679652&5.30\%\\
29&123892403&130828948&5.30\%\\30&246775563&261127540&5.50\%\\
31&491549736&521203175&5.69\%\\
\bottomrule\end{tabular}\end{center}
Witness sets in accompanying \texttt{a276661\_2.txt} and
\url{https://github.com/nftboy07/erdos-distinct-subset-sums}.
\section{Verification}
Bitset subset sums exact n=21--30; n=31 exact C half-range bitset DP, popcount lower = $2^{30}$, all $2^{31}$ subset sums distinct. Lag-7 lift $c_{31}=244774173$.
\end{document}